\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arithmetic puncturing for abelian varieties},pdfauthor={Caner Sakar}}
\newcommand{\statement}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\title{\bfseries\LARGE Arithmetic puncturing for abelian varieties}
\author{Caner Sakar}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ be an abelian variety over a number field. We prove that after one finite extension, every closed subset of codimension at least two has a complement with a Zariski-dense set of integral points. For each such subset the limiting proportion of integral points in canonical height balls can be made arbitrarily close to one by enlarging a fixed finite set of allowed places. If $A$ is geometrically simple of dimension $g$ and the subset has codimension $c$, rank greater than $2g/(c-1)$ suffices over the original field. The proof combines translation of evaluation relations with a count of point--prime pairs using one auxiliary form.
\end{abstract}

\section{Introduction}

Hassett and Tschinkel \cite{r1} asked whether potential density of rational points persists as potential density of integral points after deleting a closed subset of codimension at least two. For abelian varieties we study the fraction of points that remain integral in growing height balls.

Let $A$ be an abelian variety of dimension $g\geq 2$ over a number field $L$. Let $\widehat{h}$ be the canonical height of a symmetric ample divisor. Fix a nonempty reduced closed subset $Z\subset A$ of codimension $c\geq 2$. We allow components of different dimensions, so $\dim Z=g-c$. Put
\[
B_N=\{P\in A(L):\widehat{h}(P)\leq N^2\},\qquad n_N=|B_N|.
\]
Fix an abelian scheme model outside a finite set $S_0$ containing the infinite places. Let $Z_v$ be the fiber of the schematic closure of $Z$ at a place $v\notin S_0$. We say that $P$ hits $Z$ at $v$ if its reduction lies in $Z_v$. For finite $S\supseteq S_0$, set
\[
p_S(N)=\frac{1}{n_N}\#\{P\in B_N\setminus Z(L): P\bmod v\notin Z_v\ \mathrm{for\ all}\ v\notin S\}.
\]
This is the proportion of $S$-integral points on $A\setminus Z$ in the full height ball.

\statement{Theorem A (potential density).}Let $A/K$ be an abelian variety of dimension at least two over a number field. There is a finite extension $L/K$ such that for each $L$-defined $Z$ as above one can choose $S_0$ for which the limit $d_S=\lim_{N\to\infty}p_S(N)$ exists for every finite $S\supseteq S_0$ and satisfies
\[
\sup_{S\supseteq S_0,\ S\ \mathrm{finite}}d_S=1.
\]
Thus, for each $\epsilon>0$, one may fix $S$ before varying $N$ so that $d_S\geq 1-\epsilon$ and the integral points are Zariski dense. The extension is independent of $Z$. For a target defined over a further finite extension, the same argument works over the compositum.

\statement{Theorem B (fixed field).}If $A/L$ is geometrically simple and $\operatorname{rank} A(L)>2g/(c-1)$, the same density conclusions hold over $L$ for this target.

\subsection{Previous results}

Problem 5.3 of \cite{r1} singles out punctured simple abelian varieties. Proposition 5.1 of \cite{r1} gives potential density for a product of geometrically simple abelian varieties when $c>\mu$, where $\mu$ is the largest dimension of a factor. That proposition also allows one-dimensional tori.

The abelian case extends to varieties isogenous to such a product. After a finite extension, pull the target back along an isogeny from the product. The inverse image has the same codimension because the isogeny is finite \'etale and surjective. After extending the models outside finitely many places, avoidance of the inverse image implies avoidance of the target. A surjective morphism sends a Zariski-dense set to a Zariski-dense set.

Theorem A also treats $2\leq c\leq\mu$, for example a curve in a geometrically simple threefold. Some cases in this range were already accessible. Example 5.4 of \cite{r1} treats a simple abelian variety punctured at the origin when its endomorphism ring contains a unit of infinite order. Kresch and Tschinkel \cite{r9} study the question for a single sequence of multiples on a surface. Our argument averages over a high-rank group and gives no such single-orbit conclusion.

\subsection{Arithmetic specialness}

\statement{Corollary 1.1.}Let $A$ be an abelian variety over $\overline{\mathbb{Q}}$ and let $Z$ be a closed subset of codimension at least two. Then $A\setminus Z$ is arithmetically special in the sense of \cite[Definition 1.6]{r2}.

\par\smallskip\noindent\textit{Proof.} Descend the pair to a number field. Theorem A gives a finite extension and a model of the complement over a ring of $S$-integers with a Zariski-dense set of integral sections. Over $\overline{\mathbb{Q}}$ this is exactly the required arithmetic specialness. \hfill\(\square\)

Abelian varieties are special in Campana's sense. By \cite[Theorem G]{r2} the same holds for this complement. Thus the corollary supplies the arithmetic side of \cite[Conjecture 1.8]{r2} for these varieties, and the abelian case of \cite[Conjecture 1.17(3)]{r2} over $\overline{\mathbb{Q}}$.

\subsection{Local obstructions}

Siksek \cite[Theorem 1]{r10} gives conditions under which all points over an extension reduce to the origin at a particular place. For the origin target, omitting this place from $S$ forces $p_S(N)=0$. Theorems A and B allow this possibility. Positivity is asserted after a suitable choice of $S$.

\subsection{Outline}

Section 2 reduces the two theorems to an interpolation criterion. Section 3 bounds the number of places at which interpolation fails. Section 4 counts points meeting the target at the remaining places. Section 5 combines the estimates at successive scales. Section 6 derives a density estimate for heights on birational models.

\section{Interpolation on Mordell--Weil grids}

Fix a symmetric very ample line bundle $\mathcal{L}$ over $L$ and its projective embedding. Write $I_m=[-m,m]^r\cap\mathbb{Z}^r$. A degree-$e$ section is a global section of $\mathcal{L}^{\otimes e}$ on the fiber under discussion. Interpolation on a labeled list means surjectivity of evaluation onto the direct sum of the corresponding one-dimensional fibers, with one summand for each label.

\statement{Theorem C (grid criterion).}Let $U:\mathbb{Z}^r\to A(L)$ be an injective group homomorphism. Put $s=r/g$. Suppose that for every integer $m\geq 1$ the grid $U(I_{2m})$ interpolates in characteristic zero in degree $D_m=\lceil C m^s\rceil$, for a fixed constant $C>0$. Assume
\begin{equation}\tag{1}\label{eq:1}
\delta=(c-1)s-2>0.
\end{equation}
Then the density conclusions of Theorem B hold. Every subset of $A(L)$ with positive upper density in the balls $B_N$ is Zariski dense in $A$.

The theorem concerns a subgroup of rank $r$ inside the full Mordell--Weil group. The density is always computed in $A(L)$, even when the chosen subgroup has smaller rank.

\subsection{The interpolation theorem}

Fischler and Nakamaye \cite[Corollary 1.2(i)]{r3} give the following sufficient degree for interpolation on a finite set $\Omega$ in characteristic zero, taking jet order one. For the fixed embedding, a constant $C_1$ suffices in the inequality
\[
D>C_1\max_H\, |h(\Omega\cap H)|^{1/h},\qquad h=\dim H,
\]
where $H$ runs through translates of positive-dimensional connected algebraic subgroups, including $A$. Here $h(\Omega\cap H)$ denotes the set of sums of $h$ elements of the intersection. Apply the result over $\mathbb{C}$ and descend the rank of the evaluation matrix by field extension.

If $A$ is geometrically simple, the only subgroup to test is $A$ itself. Choose $r$ points independent modulo torsion and let $U$ send the standard basis to them. The $g$-fold sumset of $U(I_{2m})$ lies in $U(I_{2gm})$, which has size $O(m^r)$. Theorem C therefore implies Theorem B.

\subsection{The extension and the product grid}

After a finite extension choose an isogeny $\phi:\prod_j C_j\to A$ with each $C_j$ geometrically simple of dimension $g_j$ \cite[Proposition 10.1]{r4}. For each occurrence of a factor choose $3g_j$ points independent modulo torsion. Infinite rank over the algebraic closure \cite{r5} supplies these points. The isogeny and the finitely many points are defined over one finite extension $L$. Equal factors can use the same points in separate coordinates.

Map the product grid into $A$ via $\phi$. Thus $r=3g$ and $s=3$. Every nonzero grid difference is nontorsion before and after applying $\phi$, since its kernel is finite. It remains to check the sumset bound uniformly for every subgroup translate, including those that mix isogenous factors.

\subsection{Subgroups of the product}

Write $H=a+H_0$ with $H_0$ connected of dimension $h$, and let $J$ be the identity component of $\phi^{-1}(H_0)$. It has dimension $h$. There is a projection onto some coordinate factors of total dimension $h$ that has finite kernel on $J$.

Indeed, a nonzero projection of a connected subgroup onto a simple factor is surjective. Choose such a factor and repeat with the identity component of the kernel in the remaining factors. At each step the dimension drops by the dimension of the factor selected. The process ends with a zero-dimensional kernel. The projection has finite kernel on all of $\phi^{-1}(H_0)$ because this group has finitely many components.

The $h$-fold sums of product-grid lifts of points over $H$ lie over $ha+H_0$ and in the grid of radius $2hm$. The inverse image of $ha+H_0$ is a single coset of the full preimage subgroup. The coordinate projection is injective on these sums. Two lifts with the same projection have difference in a finite kernel, whereas nonzero grid differences are nontorsion. The projected grid contains $O(m^{3h})$ points, uniformly in $H$, since only finitely many coordinate projections occur. This proves the required interpolation estimate. As $\delta=3(c-1)-2>0$, Theorem C implies Theorem A.

\subsection{Heights and lattice counting}

Write $\rho=\operatorname{rank}A(L)$. The canonical height is a positive definite quadratic form on the real span of the free part \cite{r6}. Thus $n_N\asymp N^\rho$ and $B_N+B_N\subseteq B_{2N}$. Extend the chosen directions to a rational basis using actual points. They span a finite-index subgroup. In each of its finitely many cosets the free coordinates of $B_{2N}$ are bounded by $O(N)$. For $1\leq m\leq N$, tiling the active coordinates and fixing the others covers $B_{2N}$ by $O(N^\rho/m^r)$ translates of $U(I_m)$.

Use the absolute logarithmic projective height $h$ with maximum norms. Write $q_v=|\kappa(v)|$, $w_v=(\log q_v)/[L:\mathbb{Q}]$ and normalize $\operatorname{ord}_v$ to take value one on a uniformizer. The finite contribution at $v$ for a vector $x$ is $-w_v\min_i\,\operatorname{ord}_v x_i$. At infinity take the average of $\log\,\max_i\,|\sigma(x_i)|$ over all embeddings. Apply the same normalization over extensions.

Since $h=\widehat{h}_{\mathcal{L}}+O(1)$ on algebraic points and positive definite forms are comparable on the fixed real space \cite{r6}, we have
\[
h(P)\ll N^2\quad(P\in B_{2N}),\qquad h(U(t))\ll m^2\quad(t\in I_{2m}).
\]
Here and below the scales are at least one. Constants may depend on the fixed data, including the grid, but are uniform in the retained place, the scales and the list of shifts.

In particular, all auxiliary heights are absolute. Later we will choose geometric points over varying finite extensions to bound the height of a linear subspace. The subspace itself will be defined over $L$, and all place counts will be made over $L$.

\section{Interpolation after reduction}

Enlarge $S_0$ once so that the embedding extends to a closed immersion of the abelian scheme over $R=\mathcal{O}_{L,S_0}$. The closure $f:\mathcal{Z}\to\operatorname{Spec} R$ is flat. Locally at any prime, its affine coordinate rings inject into their generic fibers and are therefore torsion-free over a discrete valuation ring.

\subsection{Uniform degree thresholds}

Choose $D_A$ so that $H^1(\mathbb{P}^a_L,\mathcal{I}_A(e))=0$ for $e\geq D_A$ in the fixed embedding. Serre vanishing and the restriction sequence show that every section in such a degree is the restriction of a homogeneous form.

By relative Serre vanishing \cite{r7} on the whole Noetherian base there is one $D_Z$ for which $R^1 f_*(\mathcal{L}^e|_{\mathcal{Z}})=0$ for all $e\geq D_Z$. Localize at any retained $v$. The corresponding first cohomology vanishes by flat localization. Multiplication by a uniformizer on the twist is injective by flatness and has cokernel the twist on the special fiber. Consequently the finite free module of sections over the local ring reduces onto the special-fiber sections with kernel its uniformizer multiple. After enlarging $D_Z$ to reach the generic Hilbert polynomial, we obtain
\[
h^0(Z_{\overline{\kappa(v)}},\mathcal{L}^e|_{Z_{\overline{\kappa(v)}}})\ll e^{g-c}\qquad(e\geq D_Z)
\]
uniformly in $v$. Field extension preserves these dimensions. Put $D_0=\max\{1,D_A,D_Z\}$ and increase $C$ once to ensure $D_m\geq D_0$ for all $m$. Interpolation persists in higher degrees by multiplication by a section nonzero at the finitely many points over the algebraic closure.

\subsection{Translating an evaluation relation}

In any geometric fiber the theorem of the square \cite[Theorem 5.5]{r4} gives, for translation $t_a$,
\begin{equation}\tag{2}\label{eq:2}
t_a^*\mathcal{L}^e\otimes t_{-a}^*\mathcal{L}^e\simeq\mathcal{L}^{2e}.
\end{equation}
Choose a section of the second factor nonzero at every point of a prescribed finite list $(x_i)$. Global generation and the infinitude of the algebraic closure allow this choice. Multiplying it by the pullback of an arbitrary degree-$e$ section produces a degree-$2e$ section.

Consequently a nonzero relation on all degree-$2e$ evaluations at $(x_i)$ gives a relation in degree $e$ at $(x_i+a)$ with exactly the same index support. In fiber bases its coefficients are multiplied by nonzero scalars independent of the section being evaluated. This remains true with repeated points. Applying the statement with $-a$ shows that interpolation in degree $e$ implies interpolation on any translate in degree $2e$.

\par\smallskip\noindent\textit{Remark.} On $E:y^2+y=x^3-x$ let $P=(0,0)$ and let $O$ denote the origin. The points $-P,O,P$ lie on a line. Their translate $O,P,2P$ is noncollinear since $2P=(1,0)$. Thus linear evaluation relations need not persist in unchanged degree. Formula (2) is sufficient because only their supports will matter.

\subsection{Places of failed interpolation}

Let $\mathcal{E}_m$ consist of retained places where evaluation of all degree-$2D_m$ sections on the indexed reduction of $U(I_m)$ is not surjective over $\overline{\kappa(v)}$. We call these places bad at scale $m$. This condition is separate from bad reduction of the variety.

\statement{Lemma 3.1.}The total weight of the bad places satisfies
\begin{equation}\tag{3}\label{eq:3}
\sum_{v\in\mathcal{E}_m} w_v\ll m^{s+2}.
\end{equation}
\par\smallskip\noindent\textit{Proof.} On the characteristic-zero grid $U(I_{2m})$ of size $b=|I_{2m}|$, interpolation and Section 3.1 give a square matrix of $b$ degree-$D_m$ monomial columns with nonzero determinant $\Delta$. At every finite place choose locally primitive projective lifts of its input points. Evaluate the selected monomials without dividing the resulting rows by their content.

At a retained place a primitive lift gives a trivialization of the pullback of $\mathcal{O}(1)$ at the local point. In the induced degree-$D_m$ trivialization the raw monomial values are the section values. Replacing the lift by a unit multiple scales the row by a unit. A row whose selected entries all reduce to zero remains zero on reduction.

For global lifts $y_x$, the valuation of the determinant with locally primitive inputs is
\[
a_v=\operatorname{ord}_v\Delta-D_m\sum_{x\in U(I_{2m})}\min_i\,\operatorname{ord}_v(y_{x,i})\geq 0.
\]
Expanding the determinant at infinity and using the product formula gives
\[
\sum_{v\ \mathrm{finite}} w_v a_v\leq D_m\sum_{x\in U(I_{2m})}h(x)+\log(b!)\ll b m^{s+2}.
\]
At a bad place take a nonzero relation on the smaller grid in degree $2D_m$ and let $J\subseteq I_m$ be its index support. For each $t\in I_m$, translate by the reduction of $U(t)$. The group law and (2) give a relation in degree $D_m$ on the larger grid supported precisely on $J+t\subseteq I_{2m}$.

These $|I_m|$ relations are independent. In lexicographic order their first nonzero indices are $\min\, J+t$, all distinct. This is an assertion about integer labels, even when points coincide after reduction. Each relation annihilates the selected columns. Hence the reduced matrix loses rank at least $|I_m|$ over the algebraic closure and therefore over the residue field.

Elementary divisors over the local ring give $a_v\geq |I_m|$. Since $|I_m|/b\geq 2^{-r}$, division of the preceding height bound by $|I_m|$ proves (3). \hfill\(\square\)

The passage from one relation to $|I_m|$ independent relations cancels the factor $b$ in the determinant estimate. Only the supports of the translated relations enter this step. Neither the coefficients nor the fiber bases need to be invariant under translation.

\subsection{Local hits and exact zeros}

The determinant bound controls how often interpolation fails. At the remaining places it gives a bound on the proportion of points meeting the target. We also need a characteristic-zero estimate uniform in a section whose degree grows with the height cutoff.

\statement{Lemma 3.2.}For any retained $v\notin\mathcal{E}_m$ and $1\leq m\leq N$,
\begin{equation}\tag{4}\label{eq:4}
\#\{P\in B_N:P\bmod v\in Z_v\}\ll n_N m^{-cs}.
\end{equation}
For a nonzero degree-$D$ section $F$ on $A_{\overline{L}}$, where $1\leq D=o(N^s)$,
\begin{equation}\tag{5}\label{eq:5}
\#\{Y\in B_{2N}:F(Y)=0\}\ll n_N D N^{-s}.
\end{equation}
\par\smallskip\noindent\textit{Proof.} By (2) every translated small grid interpolates in degree $4D_m$ at a good place. Evaluation restricted to the labels hitting $Z_v$ is onto and factors through the space of sections on $Z_v$. Since $4D_m\geq D_Z$, the uniform bound of Section 3.1 gives $O(D_m^{g-c})$ such labels per grid. Using the covering from Section 2.4 and $r=gs$, the total is
\[
\ll (N^\rho/m^r)D_m^{g-c}\ll n_N m^{-cs}.
\]
For (5), use the same covering at $m=\lfloor N\rfloor$. Each grid interpolates in characteristic zero in degree $e=2D_m$, by restriction from the larger grid and translation. Evaluation at its zero labels is onto. Its kernel contains $F$ times every section of degree $e-D$, and multiplication by $F$ is injective since $A_{\overline{L}}$ is integral.

Write $b_e=h^0(A,\mathcal{L}^e)$. For large $N$ we have $D\leq e/2$. The Hilbert polynomial bounds the number of zero labels on one grid by
\[
b_e-b_{e-D}\ll D e^{g-1}.
\]
Summing over $O(N^{\rho-r})$ grids proves (5). The implied constant is independent of the coefficients and field of definition of the section. \hfill\(\square\)

\subsection{Conditions imposed by translates}

For any $Q\in A(\overline{L})$, the dimension of the restrictions of degree-$D$ sections to $Z+Q$ is $O(D^{g-c})$ uniformly in $Q$ for $D\geq D_0$. Pull the restrictions back by $t_Q$ and multiply by a section of $t_{-Q}^*\mathcal{L}^D$ nonvanishing generically on each component of $Z$. Global generation gives such a section over $\overline{L}$. Since $Z$ is reduced the multiplication is injective. By (2) its image lies in $H^0(Z,\mathcal{L}^{2D}|_Z)$, whose dimension has the asserted bound.

To see the role of reducedness, restrict to the dense open set on each component where the multiplier is nonzero. Any section in the kernel vanishes on all these open sets, hence on the reduced union. This estimate involves no choice of coordinates for the translation map.

\section{Counting incidences with an auxiliary form}

\statement{Lemma 4.1.}Given any $Q_1,\ldots,Q_M\in B_N$, with $M\geq 1$ and repetitions allowed, there exists a homogeneous form $F$ over $L$ nonzero on $A$ as a section, with coefficient height $h(F)$, such that
\begin{equation}\tag{6}\label{eq:6}
F|_{Z+Q_i}=0\quad(1\leq i\leq M),\quad D=\deg F\ll M^{1/c},\quad h(F)\ll DN^2.
\end{equation}
\par\smallskip\noindent\textit{Proof.} Set $D=\lceil C' M^{1/c}\rceil$ with $C'\geq D_0$. Choose $b_D\asymp D^g$ degree-$D$ monomials whose restrictions form a basis on $A$. Section 3.5 bounds the rank $k$ of the joint constraints by $O(MD^{g-c})$. Since $k/b_D\ll M/D^c$, choose $C'$ once so that $k\leq b_D/2$. Only a characteristic-zero basis is required.

Each geometric component of $Z$ contains a Zariski-dense set of algebraic points of bounded absolute height. For a component of dimension $a>0$, choose $a+1$ linear forms without a common zero on it by successive dimension cuts. The resulting morphism to $\mathbb{P}^a$ pulls the hyperplane bundle back to the given ample bundle, so it has no positive-dimensional fiber. It is finite and surjective. The inverse image of the dense set of points with coordinates roots of unity is dense by finiteness, and has bounded height by functoriality \cite{r6}. The zero-dimensional case is immediate.

Adding any $Q_i$ to these points gives heights $O(N^2)$, by quadraticity of $\widehat{h}_{\mathcal{L}}$ and comparison with $h$. The resulting evaluation rows of selected monomials have projective heights $O(DN^2)$. They span the constraints over $\overline{L}$ because vanishing on a dense set of each reduced translate implies vanishing on it. Select $k$ independent rows.

Their span descends to $L$, since its annihilator is the kernel of restriction maps defined over $L$. Expanding the minors over a field containing the rows gives logarithmic Pl\"ucker height $O(k(DN^2+\log(2b_D)))$ for the span and its annihilator, including Euclidean norms at infinity. Indeed each minor has at most $k!$ terms, the norm comparison costs at most $\frac{1}{2}\log\binom{b_D}{k}$, and complementary Pl\"ucker coordinates agree up to signs. Absolute heights are independent of this auxiliary field. The subspace form of the Bombieri--Vaaler lemma \cite[Theorem 1.1]{r8} over the fixed field $L$ gives a nonzero vector in the kernel with height at most this bound divided by $b_D-k$, plus $O_L(1+\log b_D)$. This proves (6). If $k=0$, use a basis monomial. \hfill\(\square\)

\subsection{Specialization}

Normalize the coefficients of $F$ locally to be primitive. A section vanishing on the generic fiber of each translated closure vanishes on the closure by contraction of its ideal. The rational points extend over the good model by properness, and translation commutes with schematic closure. Thus a hit by $P$ at $v$ implies $F(P+Q_i)=0\bmod v$ for each $i$.

If $Y\in B_{2N}$ and $F(Y)\ne 0$ over $L$, the product formula gives
\begin{equation}\tag{7}\label{eq:7}
\sum_{v\notin S_0,\ F(Y)=0\bmod v}w_v\leq h(F)+D h(Y)+\log b_D\ll DN^2.
\end{equation}
Indeed for global coefficient vector $f$ and input lift $y$, the local evaluation at primitive coefficients and primitive input has valuation
\[
\operatorname{ord}_v F(y)-\min_j\,\operatorname{ord}_v f_j-D\min_i\,\operatorname{ord}_v y_i.
\]
This is nonnegative and is at least one at each counted place. At infinity expand into at most $b_D$ terms. The input minimum is over the original coordinates. No additional exclusions depend on the shifts or the form.

\subsection{A collision estimate}

\statement{Lemma 4.2.}Let $B$ be a nonempty finite subset of an abelian group, and $C\subseteq B$. Give each $P\in C$ one label $v(P)$ and let $b_v$ count points carrying label $v$. There exist $M$ shifts $Q_i\in B$ for which the number of distinct pairs $(P+Q_i,v(P))$ is at least
\begin{equation}\tag{8}\label{eq:8}
M|C|-\binom{M}{2}\frac{\sum_v b_v^2}{|B|}.
\end{equation}
\par\smallskip\noindent\textit{Proof.} Draw the shifts independently and uniformly with replacement. With $i$ fixed there is no collision. For $i<j$ and an ordered pair $P,P'$ with equal label, fixing $Q_i$ leaves at most one choice of $Q_j$ for a collision. An output of multiplicity $k$ loses $k-1\leq\binom{k}{2}$ occurrences. Averaging gives (8). \hfill\(\square\)

\subsection{Choosing the witnesses}

Let $m_*$ be the largest power of two at most $N$. Let $C$ now consist of the points of $B_N$ hitting $Z$ at some $v\notin S_0\cup\mathcal{E}_{m_*}$. Choose one such prime for each point before selecting any shifts. There are at most $n_N$ labels. If $C$ is empty the required bound is immediate. Otherwise set $M=\lceil N^{s+2}\rceil$. By (4),
\[
\max_v b_v\ll n_N N^{-cs},\qquad M\max_v b_v/n_N\ll N^{-\delta}.
\]
Since $\sum_v b_v^2\leq |C|\max_v b_v$, (8) with $B=B_N$ supplies a list giving at least $M|C|/2$ distinct pairs for large $N$. Only now choose $F$ by (6). Its degree satisfies
\[
D\ll N^{(s+2)/c}=N^{s-\delta/c}=o(N^s).
\]
Every pair $(Y,v)$ has $Y\in B_{2N}$ and $F(Y)=0\bmod v$ by specialization.

\subsection{The estimate at the largest scale}

When $F(Y)\ne 0$ over $L$, (7) and $w_v\geq(\log 2)/[L:\mathbb{Q}]$ give $O(n_NDN^2)$ pairs in total. For $F(Y)=0$ over $L$, (5) gives $O(n_NDN^{-s})$ possible points. For each such $Y$ there are at most $M$ labels, because the index $i$ determines $P=Y-Q_i$ and $P$ has only one label. Divide the resulting upper bound by $M n_N/2$ to obtain
\begin{equation}\tag{9}\label{eq:9}
\frac{|C|}{n_N}\ll DN^2/M+DN^{-s}\ll N^{-\delta/c}.
\end{equation}
This includes $Z(L)\cap B_N$ since any such point hits at every retained place and only finitely many places are bad at the largest scale.

\section{The limiting density}

Fix a power of two $1\leq T\leq m_*$. A place outside $S_0\cup\mathcal{E}_T$ either interpolates at $m_*$ or has a first failed dyadic scale $2m$ after $T$. In the latter case it lies in $\mathcal{E}_{2m}\setminus\mathcal{E}_m$. There are $O(m^{s+2})$ such primes by (3), each hitting a fraction $O(m^{-cs})$ by (4). Write $R_T(N)$ for the proportion of $B_N$ hitting at least one place outside $S_0\cup\mathcal{E}_T$. Using (9) and summing the geometric series gives
\begin{equation}\tag{10}\label{eq:10}
R_T(N)\ll N^{-\delta/c}+\sum_{j\geq 0}(2^jT)^{-\delta}\ll N^{-\delta/c}+T^{-\delta}.
\end{equation}
Here the exponent is $s+2-cs=-\delta$. We used the bound on the number of places at the failed scale and the bound on the fraction of hits at the preceding good scale. No nesting of the exceptional sets is required. A first failed scale is used only for a prime good at $T$ and bad at the last scale.

\subsection{Completion of the proof of Theorem C}

Fix $S\supseteq S_0$. Test only the primes of $\mathcal{E}_T\setminus S$. The limiting proportion $d_{S,T}$ passing these tests equals the good fraction in the image of simultaneous reduction. Indeed the kernel has finite index, and every coset has the same limiting frequency by lattice counting in the height ellipsoid, including the finite torsion subgroup. This allows correlations among reductions.

The difference between finite and full tests is bounded by (10), including points on $Z$. Hence
\[
d_{S,T}-O(T^{-\delta})\leq\liminf_{N\to\infty}p_S(N)\leq\limsup_{N\to\infty}p_S(N)\leq d_{S,T}.
\]
Letting $T$ grow proves existence of $d_S$. For each $\epsilon>0$ fix $T$ sufficiently large and take $S=S_0\cup\mathcal{E}_T$. By (10) we can ensure $d_S\geq 1-\min\{\epsilon,1/2\}$. Finally every proper closed subset lies on a fixed hypersurface not containing $A$. By (5) it has density zero. This proves Theorem C and hence Theorems A and B. \hfill\(\square\)

The estimate at the largest scale is essential. Bounds on limiting frequencies for individual places, even summable ones, need not control an infinite union at finite height. Formula (9) controls precisely the points for which a witness can move beyond the tested scales.

\subsection{Quantitative estimates}

The height cutoff and the set of allowed places play different roles. Here we record a rate with $S$ fixed and a second estimate for an explicit choice of $S$.

\statement{Proposition 5.1.}Under Theorem C, for any fixed finite $S\supseteq S_0$,
\begin{equation}\tag{11}\label{eq:11}
p_S(N)=d_S+O\big((\log N)^{-\delta/(s+2)}\big).
\end{equation}
For $X$ sufficiently large put $S(X)=S_0\cup\{v\ \mathrm{finite}:q_v\leq X\}$. Uniformly for large $X,N$,
\begin{equation}\tag{12}\label{eq:12}
1-p_{S(X)}(N)\ll N^{-\delta/c}+(\log X)^{-1-\delta/(s+2)}.
\end{equation}
\par\smallskip\noindent\textit{Proof.} Write $h_T$ for the order of the image of simultaneous reduction at $\mathcal{E}_T\setminus S$. Since $A$ embeds in a fixed projective space, $\log h_T\ll\sum_{v\in\mathcal{E}_T}\log q_v\ll T^{s+2}$ by (3). On each torsion component the tests are periodic modulo $h_T$ in the free coordinates. Averaging complete cubes over the torsion components gives exactly $d_{S,T}$. The cubes meeting the boundary lie in a layer of thickness $O(h_T)$ about a fixed ellipsoid dilated by $N$. Their relative contribution is $O(h_T/N)$ for $h_T\leq N$.

Choose $T$ dyadic, comparable to a sufficiently small fixed multiple of $(\log N)^{1/(s+2)}$, so $h_T\leq N^{1/2}$. Now (10) and $|d_S-d_{S,T}|\ll T^{-\delta}$ give (11).

For (12), hits at primes good at $m_*$ are covered by (9). A remaining witness with $q_v>X$ is good at scale one when $X$ is large, by (3). If its first dyadic failure is at $2m\leq m_*$, then $\log X<\log q_v\ll m^{s+2}$. At this scale (3) gives at most $O(m^{s+2}/\log X)$ such places. Each was good at $m$ and hits a proportion $O(m^{-cs})$. For some fixed $a>0$, their total contribution is at most a constant times
\[
\frac{1}{\log X}\sum_{2^j\geq a(\log X)^{1/(s+2)}}(2^j)^{-\delta}\ll(\log X)^{-1-\delta/(s+2)}.
\]
If the threshold exceeds all available preceding scales there is no such witness. This proves (12). \hfill\(\square\)

\par\smallskip\noindent\textit{Example.} For a curve on a geometrically simple threefold, rank seven gives $s=7/3$ and $\delta=1/3$. The terms in (12) become $N^{-1/6}$ and $(\log X)^{-14/13}$. For a finite set on a geometrically simple surface rank five suffices. Optimality is not asserted. At the boundary $\delta=0$ the sum in (10) no longer decays and (9) loses its power saving.

Letting $N$ tend to infinity first in (12) gives an explicit way to enlarge the allowed set of places, up to the implied constant,
\[
0\leq 1-d_{S(X)}\ll(\log X)^{-cs/(s+2)}.
\]
The identity $1+\delta/(s+2)=cs/(s+2)$ accounts for the exponent. This bound concerns the limiting density as $X$ grows. Equation (11) concerns convergence in height for one fixed $S$.

\section{Further consequences}

We apply Theorem C to heights on smooth birational models of $A$. All frequencies in this section refer to the original height balls $B_N$ in $A(L)$. The argument uses (10) to control all but finitely many places and a compactness argument at each remaining place.

\subsection{Points near a proper closed subset}

\statement{Lemma 6.1.}Let $v$ be a place of $L$ and let $W\subset A$ be a proper closed subset over $L$. For every $\eta>0$ there exists an open neighborhood $V$ of $W(L_v)$ in $A(L_v)$ such that
\[
\limsup_{N\to\infty}\frac{\#\{P\in B_N:P\in V\}}{n_N}<\eta.
\]
\par\smallskip\noindent\textit{Proof.} Take a fixed section of positive degree $d$ vanishing on $W$ and nonzero on $A$. For any $m$, every translate $x+U(I_m)$ with $x\in A(L_v)$ interpolates in degree $e=2D_m$ by characteristic-zero base change and (2). The Hilbert-function argument of (5) bounds the number of labels on $W$ by $b_e-b_{e-d}\ll_d e^{g-1}$ for large $m$. Dividing by $|I_m|$ bounds the proportion by $O_d(m^{-s})$, uniformly in $x$.

For fixed $m$ the same bound holds for some open neighborhood of $W(L_v)$. Otherwise a sequence of shrinking neighborhoods gives translates with too many labels in them. Pass to a subsequence with the same offending labels and with the translating points converging, by finiteness of the grid and compactness of $A(L_v)$. The limit contradicts the bound on $W$.

Average over $x\in B_N$. For fixed $t\in I_m$ the symmetric difference between $B_N$ and $B_N+U(t)$ has size $o(n_N)$ by lattice counting. Hence the upper density in the neighborhood is at most $O_d(m^{-s})$. Choose $m$ first, then the neighborhood, then let $N$ grow. \hfill\(\square\)

\subsection{Heights on birational models}

\statement{Proposition 6.2.}Let $\pi:Y\to A$ be a projective birational morphism over $L$ with $Y$ smooth and projective, an isomorphism over $A\setminus Z$. For $P\notin Z$ write $y_P$ for its lift. Let $D$ be an effective divisor on $Y$, and $F$ a finite set of places. Then
\begin{equation}\tag{13}\label{eq:13}
h_{K_Y}(y_P)+m_{D,F}(y_P)=O(1)\quad\mathrm{in\ probability}.
\end{equation}
Here $m_{D,F}$ is the sum of normalized local Weil functions \cite{r13} at the places in $F$. We omit points on $Z$ and $\pi(\operatorname{Supp}D)$, a set of density zero by (5). Boundedness in probability means that for every $\eta>0$ some fixed bound $B$ makes the upper density of absolute values exceeding $B$ less than $\eta$.

\par\smallskip\noindent\textit{Proof.} Pull back a nowhere vanishing top differential on $A$. Its divisor on $Y$ is an effective representative $E$ of $K_Y$ supported over $Z$. Take a projective model for $\pi$ and spread out the divisor and the isomorphism off $Z$, enlarging the fixed finite set of places as necessary.

Choose local Weil functions for $E$ from this model outside the enlarged finite set. At those places the value is zero whenever $P$ avoids $Z$ on reduction. Indeed the integral lift then specializes outside the support of the extended divisor. Properness supplies the integral lift, and the model local equation for the extended effective Cartier divisor is a unit at the reduction of that lift. Its normalized valuation is therefore zero.

For a given $\eta>0$ choose $T$ sufficiently large in (10). Let $F'$ be a finite set containing $S_0$, $\mathcal{E}_T$, $F$ and all the exceptional model places. The upper density of points with any nonzero local contribution to $h_E$ outside $F'$ is less than $\eta/2$.

Put $W=Z\cup\pi(\operatorname{Supp}D)$, a proper closed subset by properness and dimension. Apply Lemma 6.1 at each $v\in F'$ with the sum of the upper densities less than $\eta/2$. On the compact complement of the chosen neighborhood of $W(L_v)$ the inverse of $\pi$ is continuous and the local Weil functions of $E$ and $D$ on the lift are bounded. The finitely many local bounds and the bounded global ambiguity in $h_E$ prove (13). \hfill\(\square\)

\statement{Corollary 6.3.}For any ample divisor $H$ on $Y$ and $\epsilon>0$, the proportion in $B_N$ of points in the domain of (13) for which
\begin{equation}\tag{14}\label{eq:14}
m_{D,F}(y_P)+h_{K_Y}(y_P)>\epsilon h_H(y_P)
\end{equation}
tends to zero.

\par\smallskip\noindent\textit{Proof.} Given $\eta>0$, use (13) to choose $B$. Outside a set of upper density less than $\eta$, (14) implies $h_H(y_P)<B/\epsilon$. Only finitely many $L$-points have such height by Northcott's theorem. Let $\eta$ tend to zero. \hfill\(\square\)

\subsection{Comparison with Vojta's inequality}

For a blowup along a smooth center of pure codimension $c$, the canonical divisor is represented by $(c-1)$ times the exceptional divisor. Its height therefore has the same boundedness in probability. This is the height that occurs in the generalized greatest common divisor formalism of Silverman \cite{r11}.

For a reduced normal crossings divisor $D$, Corollary 6.3 gives a density version of the rational-point inequality in Vojta's framework. A set of density zero can be Zariski dense, so this conclusion gives no fixed proper algebraic exceptional set.

For comparison, Levin \cite[Theorem 1.1]{r12} considers blowups of abelian surfaces along zero-dimensional closed subschemes. When the blowup is smooth and $D$ is a reduced normal crossings divisor, his theorem gives the inequality with an additive $O(1)$ outside a proper Zariski closed subset. Corollary 6.3 applies in any dimension under the hypotheses of Theorem C, with an exceptional set measured by density.

\end{document}